\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[skip=.55\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Samuel Korsky},pdftitle={Subpolynomial Bounds for Powers of Dense Polynomials}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\proofstep}[1]{\par\noindent\textit{#1.}\enspace\ignorespaces}
\makeatletter
\renewcommand{\@maketitle}{\begin{center}
{\LARGE\@title\par}\vspace{1.0\baselineskip}
{\large\@author\par}\vspace{0.8\baselineskip}
{\normalsize\@date\par}
\end{center}}
\makeatother
\title{Subpolynomial Bounds for Powers of Dense Polynomials}
\author{Samuel Korsky}
\date{December 13, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\bigskip

\begin{abstract}
\noindent For each fixed integer $k\ge2$ and every sufficiently large $d$, we construct a degree-$d$ integer polynomial with all $d+1$ coefficients nonzero whose $k$th power has at most $\exp\!\big(O_k((\log d)^{2/3})\big)$ terms. There is also a sequence of dense integer polynomials $F_d$ of degree $d$ such that $F_d^j$ has $d^{o(1)}$ terms for every fixed $j\ge2$.
\end{abstract}

\section{Introduction}

How sparse can the square of a dense polynomial be? Write $t(g)$ for the number of nonzero coefficients of $g$. A polynomial $g$ of degree $d$ is \emph{dense} if $t(g)=d+1$. If all its coefficients are positive, then $t(g^2)=2d+1$. With both signs, most of these coefficients can vanish.

R\'edei asked for the least possible value of $t(g^2)$ given $t(g)$. In 1947 R\'enyi, reporting on joint work with Kalm\'ar and R\'edei, gave a dense polynomial with 29 terms whose square has only 28~\cite{renyi}. Even this small saving can be amplified. If $g$ is this polynomial, then
\[
\prod_{i=0}^{r-1}g(x^{29^i})
\]
has all $29^r$ terms by uniqueness of base-$29$ expansion, while its square has at most $28^r$ terms. Thus the exponent $\log 28/\log 29<1$ is already attainable along a sequence of degrees.

Erd\H{o}s obtained $O(n^{1-\delta})$ terms in the square for some $\delta>0$ and every input size $n$, allowing gaps in the exponents~\cite{erdos}. Verdenius obtained power savings for squares and cubes of dense polynomials in every degree~\cite{verdenius,cd}. For squares his exponents were $\log 6/\log 9$ over the integers and $\log 8/\log 13$ over the reals. Unsolved Lab reported an integer exponent of approximately $0.812807$~\cite{lab}.

How small can the exponent be? Schinzel proved the R\'enyi--Erd\H{o}s conjecture that $t(g^2)$ tends to infinity with $t(g)$ over $\mathbb C$, and proved the same for every fixed power~\cite{schinzel87}. For dense $g$ of degree $d\ge1$ and $k\ge2$, Schinzel and Zannier~\cite[Theorem~1]{sz} showed that
\[
t(g^k)\ge 2+\frac{\log d}{\log(4k)}.
\]
Bukh asked whether $t(g^2)\ge t(g)^\varepsilon$ for some absolute $\varepsilon>0$ and all real polynomials $g$~\cite{bukh}.

In earlier work~\cite{korsky} we obtained $t(g^2)\le4\sqrt{2d}+O(d^{1/4})$ for dense integer polynomials. The author also learned that in an independent work done a few days prior to the creation of this manuscript, Elgamal answered Bukh's question in the negative with the bound $t(g^2)\le\exp\!\big(O((\log d)^{3/4})\big)$~\cite{elgamal}. Both constructions work in every sufficiently large degree. In particular, Elgamal's bound gives $t(g^2)<\sqrt d$, as asked by FrontierMath~\cite{epoch}. Our first result lowers the exponent of $\log d$ and applies to any prescribed power.

\begin{theorem}[One prescribed power]\label{thm:one}
Fix an integer $k\ge2$. For every sufficiently large $d$, there is a dense $f\in\Z[x]$ of degree $d$ with
\[
t(f^k)\le \exp\!\big(O_k((\log d)^{2/3})\big).
\]
\end{theorem}

The polynomial in Theorem~\ref{thm:one} depends on $k$. What happens if the same polynomial must work for several powers? For each fixed $m\ge2$, Coppersmith and Davenport constructed a single dense real polynomial $F$ of degree $d$ with $t(F^j)=O_m(d^{1-\delta_m})$ for every $2\le j\le m$, where $\delta_m>0$~\cite[Theorem~2]{cd}. Over the integers we obtained $O_m(\sqrt d)$ and asked whether some fixed $m$ forces $\max_{2\le j\le m}t(F^j)\ge d^c$ for some $c>0$~\cite{korsky}. Our second result answers this question in the negative.

\begin{theorem}[Simultaneous powers]\label{thm:all}
There is a sequence of dense polynomials $F_d\in\Z[x]$ of degree $d$ such that, for every fixed integer $j\ge2$,
\[
t(F_d^j)=d^{o(1)}\qquad(d\to\infty).
\]
\end{theorem}

It suffices to make the square and cube sparse together. Indeed, every integer $j\ge2$ is a sum of twos and threes, and $t(gh)\le t(g)t(h)$. For example, $t(F_d^5)\le t(F_d^2)t(F_d^3)$.

Which compositions are sparse on this same sequence? Given $P\in\Z[x]$ of degree $m\ge2$, our earlier construction~\cite{korsky} gives $t(P(f))=O_m(\sqrt d)$ with $f$ depending on $P$. For the sequence in Theorem~\ref{thm:all} we have $t(P(F_d)-P'(0)F_d)\le1+\sum_{j=2}^m t(F_d^j)=d^{o(1)}$. Thus $t(P(F_d))=d^{o(1)}$ if $P'(0)=0$. Otherwise $t(P(F_d))\sim d$, since the other powers can add or cancel only $d^{o(1)}$ terms.

Both constructions use a Laurent polynomial $R$ in $r$ variables containing the monomial $Z_1\cdots Z_r$. Section~\ref{sec:digits} turns this monomial into a dense polynomial by using one variable for each digit in a base-$B$ expansion. In a power of $R$, only the variables with positive exponent can contribute a long geometric sum. In Section~\ref{sec:one} we arrange that each monomial of $R^k$ has at most one positive exponent. In Section~\ref{sec:all} we make the proportion of positive exponents arbitrarily small in both $R^2$ and $R^3$.

\section{From Laurent polynomials to dense polynomials}\label{sec:digits}

To see why the signs of the exponents matter, put $Z=1/(1-X)$. Then
\[
(1-X^q)Z=1+X+\cdots+X^{q-1},\qquad (1-X^q)Z^{-1}=(1-X^q)(1-X).
\]
The first expression has $q$ terms and the second has only four for $q\ge2$. We use this distinction once for each digit, with two parameters in the numerator of $Z$ to keep track of cancellations. Write $[m]R$ for the coefficient of the monomial $m$ in $R$.

\begin{lemma}\label{lem:digits}
Let $R\in\Q[Z_1^{\pm1},\ldots,Z_r^{\pm1}]$, where $r\ge2$. Suppose $[Z_1\cdots Z_r]R\ne0$ and every exponent in $R$ lies in $[-M,M]$ for an integer $M\ge1$. Let $s_j$ be the largest number of positive exponents in any one monomial of $R^j$. For every $d\ge(4Mr^2)^r$, there is a dense $f\in\Z[x]$ of degree $d$ satisfying
\begin{equation}\label{eq:transfer}
\log t(f^j)\le \frac{s_j}{r}\log d+O_j\big(r\log(2M)\big)\qquad(j\ge2).
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{The substitution} Fix an integer $q\ge2$ and put $B=M(q+1)+1$. For $1\le i\le r$, let
\[
X_i=x^{B^{i-1}},\qquad U_i=1-X_i^q,\qquad V_i=a_i+b_iX_i,
\]
where the $a_i,b_i$ are independent parameters. Form
\[
f_q=\left(\prod_{i=1}^r U_i^M V_i^M\right)R\left(\frac{V_1}{1-X_1},\ldots,\frac{V_r}{1-X_r}\right).
\]
For $j\ge1$, a monomial of $R^j$ with exponent $e$ at $Z_i$ contributes the factor
\begin{equation}\label{eq:local}
U_i^{jM}V_i^{jM+e}(1-X_i)^{-e}
\end{equation}
to the corresponding term of $f_q^j$. Since $|e|\le jM$ and $1-X_i$ divides $U_i$, this is a polynomial of degree $jM(q+1)=j(B-1)$ in $X_i$. In particular $\deg f_q\le (B-1)\sum_{i=1}^r B^{i-1}=B^r-1$.

\proofstep{Density} For $j=1$, the factor~\eqref{eq:local} is homogeneous of degree $M+e$ in $a_i,b_i$. Taking the part of degree $M+1$ in each pair therefore singles out the monomial $Z_1\cdots Z_r$ of $R$. Its contribution is a nonzero multiple of
\[
\prod_{i=1}^r U_i^{M-1}(1+X_i+\cdots+X_i^{q-1})V_i^{M+1}.
\]
For each $i$, the first two factors cover the exponents $0,\ldots,Mq-1$ in $M$ disjoint blocks of length $q$. The last factor adds shifts $0,\ldots,M+1$. Distinct shifts have different powers of $b_i$, so they cannot cancel. Thus every exponent from $0$ through $M(q+1)=B-1$ occurs at each digit.

Every integer from $0$ through $D_q=B^r-1$ has a unique expansion in these $r$ digits. Hence each coefficient of $f_q$ in this range is a nonzero polynomial in the parameters. Their product is nonzero, so it is nonzero at some integer point. Specialize the parameters at this point. Clearing denominators gives a dense integer polynomial of degree $D_q$.

\proofstep{Counting terms} If $e\le0$, the last two factors in~\eqref{eq:local} have product of degree $jM$. The first has $jM+1$ terms, so~\eqref{eq:local} has at most $(jM+1)^2$ terms. If $e>0$, it has at most $j(B-1)+1\le(2jM+1)q$ terms by degree. Since $R^j$ has at most $(2jM+1)^r$ terms, each with at most $s_j$ positive exponents, we get
\[
t(f_q^j)\le (2jM+1)^{3r}q^{s_j}.
\]

\proofstep{All degrees} Take $q$ largest with $D_q\le d$. The hypothesis on $d$ gives $q\ge r^2$, so
\[
\frac{D_{q+1}+1}{D_q+1}=\left(1+\frac{M}{M(q+1)+1}\right)^r\le(1+1/q)^r\le e^{1/r}<2.
\]
If $D_q<d$, multiply $f_q$ by $1+\lambda x^{d-D_q}$. Since $d<D_{q+1}<2D_q+1$, the two intervals of exponents cover $[0,d]$, and each coefficient excludes at most one integer $\lambda$. This costs a factor of at most $j+1$ in the $j$th power. Since $q^r\le d$, we obtain~\eqref{eq:transfer}.
\end{proof}

\section{One prescribed power}\label{sec:one}

The starting point for squares already appears in R\'enyi's proof of Lemma~B~\cite{renyi}. Truncating the series for $\sqrt{1+y}$ gives a polynomial whose square has a gap after the linear term. For example,
\[
\left(1+\frac y2-\frac{y^2}{8}\right)^2=1+y-\frac{y^3}{8}+\frac{y^4}{64}.
\]
Elgamal~\cite{elgamal} uses successive Laurent expansions of a square root. Here we multiply copies of one truncated series. We choose their arguments so that a term beyond the gap in one factor forces every later exponent to be negative.

\begin{proof}[Proof of Theorem~\ref{thm:one}]
Fix $r\ge2$. Put $N=(k+1)^{r-1}$ and truncate the series for $(1+y)^{1/k}$ at degree $N$. The resulting polynomial
\[
p(y)=\sum_{m=0}^N\binom{1/k}{m}y^m
\]
has all coefficients nonzero and satisfies $p(y)^k\equiv1+y\pmod{y^{N+1}}$. Set
\[
Y_i=Z_i^2\prod_{\ell>i}Z_\ell^{-2k},\qquad R=\prod_{i=1}^r\frac{p(Y_i)}{Z_i}.
\]

\proofstep{The required monomial} Choosing $Y_i^{m_i}$ in the $i$th factor gives exponent $2m_i-1-2k\sum_{\ell<i}m_\ell$ at $Z_i$. For all these exponents to equal one we must have
\[
m_i=1+k\sum_{\ell<i}m_\ell=(k+1)^{i-1}.
\]
For squares in three variables this gives $1,3,9$. In general, $m_r=N$, so all the required terms are present. The choices are unique, so $[Z_1\cdots Z_r]R\ne0$.

\proofstep{Using the gap} In $R^k$, choosing $Y_i^{h_i}$ from $p(Y_i)^k$ gives exponents
\[
e_i=2h_i-k-2k\sum_{\ell<i}h_\ell,\qquad h_i\in\{0,1\}\cup\{N+1,\ldots,kN\}.
\]
If $e_i>0$, then $h_i\ge2$, and hence $h_i\ge N+1$. For every $j>i$ we now have
\[
e_j\le 2kN-k-2k(N+1)<0.
\]
Thus each monomial of $R^k$ has at most one positive exponent.

\proofstep{Choosing $r$} The exponents in $R$ are bounded in absolute value by $M=2krN$. Since $\log(2M)=O_k(r)$, the two contributions in~\eqref{eq:transfer} are at most $(\log d)/r$ and $O_k(r^2)$. To balance them take $r=\lfloor(\log d)^{1/3}\rfloor$. Then $r\log(4Mr^2)=O_k(r^2)=o(\log d)$, so Lemma~\ref{lem:digits} applies for all sufficiently large $d$ and gives
\[
\log t(f^k)\le\frac{\log d}{r}+O_k(r^2)=O_k\big((\log d)^{2/3}\big).\qedhere
\]
\end{proof}

\section{Several powers at once}\label{sec:all}

The truncated square root gives a long gap in the square. Its cube agrees through degree $N$ with $(1+y)^{3/2}$, which has no gap at all. To handle both powers we relax the condition on $R$. It suffices that in every monomial of $R^2$ and $R^3$ the fraction of positive exponents be small.

Our plan is to replace an exponent $h$ by $K$ nonnegative integers of mean $h$, then repeat. We need a rule that allows $1$ to split into $K$ ones and forces an unequal split whenever $2\le h\le K$. The next lemma gives such a rule.

\begin{lemma}\label{lem:split}
For every integer $K\ge3$, there is a homogeneous polynomial $S\in\Q[X_1,\ldots,X_K]$ of degree $K$ such that, writing $P=X_1\cdots X_K$,
\[
[P]S=1,\qquad [P^h]S^h=0\quad(2\le h\le K).
\]
\end{lemma}

\begin{proof}
Take
\[
S=P\left(1+\sum_{i=1}^{K-1}\frac{X_{i+1}}{X_i}+\sum_{h=2}^K c_h\frac{X_1}{X_h}\right).
\]
To compute $[P^h]S^h$, choose $h$ terms from the parentheses whose variable parts multiply to $1$. A choice of $X_1/X_h$ requires each of $X_2/X_1,\ldots,X_h/X_{h-1}$. Indeed, for each $i<h$, $X_1/X_h$ raises the total degree in $X_1,\ldots,X_i$ by one, and only $X_{i+1}/X_i$ can lower it.

This uses all $h$ choices, in any of $h!$ orders. A ratio $X_1/X_\ell$ with $\ell>h$ would require more than $h$ choices. Thus $[P^h]S^h$ is $h!c_h$ plus an expression in $c_2,\ldots,c_{h-1}$. We can therefore choose $c_2,\ldots,c_K$ successively in $\Q$ to make these coefficients vanish. The first two equations, $1+2c_2=0$ and $1+6c_2+6c_3=0$, give $c_2=-1/2$ and $c_3=1/3$. The coefficient of $P$ in $S$ remains one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Fix $K\ge3$ and take $S$ as in Lemma~\ref{lem:split}. By homogeneity, the exponents in each monomial of $S^h$ have mean $h$. For $2\le h\le K$ the lemma says they cannot all be equal.

\proofstep{Recording the exponents} Take a rooted tree with $D$ levels numbered $0,\ldots,D-1$, where $D$ will be chosen later. Each vertex before the last level has $K$ children. Give each vertex $v$ its own variable $Y_v$. Put $A_v=Y_v$ at the leaves and, for a vertex $v$ with children $v_1,\ldots,v_K$, put
\[
A_v=Y_v S(A_{v_1},\ldots,A_{v_K}).
\]
Write $A$ for the polynomial at the root. In a monomial of $A^j$, let $h_v$ be the exponent of $Y_v$. The root has exponent $j$. At each vertex before the last level,
\[
X_1^{h_{v_1}}\cdots X_K^{h_{v_K}}\quad\text{occurs in }S^{h_v},
\]
since the power of each $A_{v_i}$ is recorded by the exponent of $Y_{v_i}$. In particular, choosing the term $X_1\cdots X_K$ at every step is the unique way to obtain $\prod_v Y_v$ in $A$, and its coefficient is one.

\proofstep{Averaging over the levels} Fix $j=2$ or $3$ and a monomial of $A^j$. Since the children of each vertex have mean exponent $h_v$, the mean on every level is $j$. Hence at most a fraction $j/K$ of any level has $h_v>K$. For $2\le h_v\le K$ we use the fact that each unequal split increases the average of $2^{-h_v}$. Indeed, the arithmetic--geometric mean inequality gives
\[
\frac1K\sum_{i=1}^K 2^{-h_{v_i}}\ge 2^{-(h_{v_1}+\cdots+h_{v_K})/K}=2^{-h_v}.
\]
For $2\le h_v\le K$ the inequality is strict. In this range the child exponents are nonnegative integers of sum at most $K^2$, so there are only finitely many possibilities. The difference is therefore at least some $\delta_K>0$.

Let $u_t$ be the average of $2^{-h_v}$ on level $t$ and $p_t$ the fraction of that level with $2\le h_v\le K$. Averaging the inequality gives $u_{t+1}-u_t\ge\delta_K p_t$ for $t<D-1$. Since $0\le u_t\le1$ and $p_{D-1}\le1$,
\[
\sum_{t=0}^{D-1}p_t\le\delta_K^{-1}+1.
\]
Choose $D$ so large that $(\delta_K^{-1}+1)/D\le1/K$. Averaged over the $D$ levels, the fraction of vertices with $h_v\ge2$ is at most $1/K+j/K\le4/K$.

\proofstep{Giving the levels equal weight} Assign $K^{D-1-t}$ new variables to each vertex at level $t$. There are $K^t$ vertices on that level, so each level receives $K^{D-1}$ variables. Denote the resulting $r=DK^{D-1}$ variables by $Z_1,\ldots,Z_r$. In $A$ replace each $Y_v$ by the product of the squares of the variables assigned to $v$, then divide by $Z_1\cdots Z_r$ to obtain $R$.

Each vertex has its own nonempty set of variables, so distinct monomials remain distinct. In particular $\prod_v Y_v$ gives $Z_1\cdots Z_r$ in $R$ with coefficient one. In $R^j$ each variable assigned to $v$ has exponent $2h_v-j$, which can be positive only if $h_v\ge2$. Hence $s_2,s_3\le4r/K$.

\proofstep{One sequence for all powers} Both $r$ and the largest absolute exponent of $R$ depend only on $K$. Lemma~\ref{lem:digits} therefore gives, in every sufficiently large degree $d$, a dense $f\in\Z[x]$ with
\[
\max\{t(f^2),t(f^3)\}\ll_K d^{4/K}.
\]
For each $d$ choose $F_d$ minimizing this maximum among dense integer polynomials of degree $d$. Such a minimum exists because we are minimizing a positive integer. Given $\varepsilon>0$, take $K>4/\varepsilon$. The bound for $F_d$ is then less than $d^\varepsilon$ for all sufficiently large $d$, so the maximum is $d^{o(1)}$. Finally, write any fixed $j\ge2$ as $2a+3b$ with $a,b$ nonnegative integers. Then
\[
t(F_d^j)\le t(F_d^2)^a\,t(F_d^3)^b=d^{o(1)}.\qedhere
\]
\end{proof}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{.24\baselineskip}
\setlength{\parskip}{0pt}
\setlength{\parsep}{0pt}

\bibitem{bukh} B. Bukh, \href{https://www.borisbukh.org/problems.html}{Interesting problems that I cannot solve}, question on the number of terms of a square.

\bibitem{cd} D. Coppersmith and J. H. Davenport, \href{https://doi.org/10.4064/aa-58-1-79-87}{Polynomials whose powers are sparse}, \emph{Acta Arith.} \textbf{58} (1991), 79--87.

\bibitem{elgamal} M. Elgamal, \href{https://doi.org/10.5281/zenodo.25135502}{Polynomials whose squares have few terms: a subpolynomial upper bound}, Zenodo preprint, version~1, 2026.

\bibitem{epoch} Epoch AI, \href{https://epoch.ai/frontiermath/open-problems/polynomial-square-few-coefficients}{Dense polynomials whose squares are sparse}, \emph{FrontierMath Open Problems}, 2026.

\bibitem{erdos} P. Erd\H{o}s, \href{https://www.renyi.hu/~p_erdos/1949-08.pdf}{On the number of terms of the square of a polynomial}, \emph{Nieuw Arch. Wisk.} (2) \textbf{23} (1949), 63--65.

\bibitem{korsky} S. Korsky, \href{https://hexagonmath.org/2611.01274v1}{Dense integer polynomials with sparse powers}, Hexagon 2611.01274v1, 2026.

\bibitem{renyi} A. R\'enyi, \href{https://static.renyi.hu/renyi_cikkek/1947_On_the_minimal_number_of_terms_of_the_square_of_a_polynomial.pdf}{On the minimal number of terms of the square of a polynomial}, \emph{Hungarica Acta Math.} \textbf{1} (1947), no.~2, 30--34.

\bibitem{schinzel87} A. Schinzel, \href{https://doi.org/10.4064/aa-49-1-55-70}{On the number of terms of a power of a polynomial}, \emph{Acta Arith.} \textbf{49} (1987), 55--70.

\bibitem{sz} A. Schinzel and U. Zannier, \href{https://doi.org/10.4171/RLM/534}{On the number of terms of a power of a polynomial}, \emph{Rend. Lincei Mat. Appl.} \textbf{20} (2009), 95--98.

\bibitem{lab} Unsolved Lab, \href{https://unsolvedlab.com/problems/sparse-squares}{Dense polynomials, sparse squares}, research report, September 2026.

\bibitem{verdenius} W. Verdenius, \href{https://mathscinet.ams.org/mathscinet/relay-station?mr=33267}{On the number of terms of the square and the cube of polynomials}, \emph{Indag. Math.} \textbf{11} (1949), 459--465.
\end{thebibliography}
\end{document}